\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amssymb,amsmath,enumitem}
\usepackage[hidelinks,hypertexnames=false]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\q}{\mathbf q}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\rk}{rank}
\newcommand{\Sp}{\prod_{\alpha\in S^+}(1-q_\alpha t^{-\alpha})}

\title{When does the Hesselink-type formula hold?}
\author{Jaideep Sai Padhi}
\address{Purdue University}
\email{jpadhi@purdue.edu}
\date{December 27, 2026}

\begin{document}

\begin{abstract}
Krylov and Wang gave a $q$-character formula for the nilpotent cone of a Hesselink-type representation. They proved
it under two freeness assumptions, and they found a cofree Hesselink-type representation for which it fails. We show
what decides the formula. For a Hesselink-type representation $V$, it holds exactly when two quantities agree. The
first measures, through higher $\Tor$ groups, how far $V$ is from being cofree. The second is the Weyl induction of a
similar measure of how far $\C[V^{\rho^\vee}]$ is from being free over its torus invariants. This explains their
counterexample. For cyclic quivers with any dimension vector, we show that the formula holds exactly for the
Hesselink-type ones, and we decide which these are by an explicit inequality.
\end{abstract}

\maketitle

\section{Introduction}

We use the notation of Krylov and Wang \cite{KW}. Let $G$ be a connected reductive group with maximal torus $T$, Weyl
group $W$ and Weyl vector $\rho$. Let $V=\bigoplus_{k=1}^lV_k$ be a representation with weight multiset $S$. We grade
it by $\q=(q_1,\dots,q_l)$, and we write $q_\alpha=q_k$ when $\alpha$ is a weight of $V_k$. We split
$S=S^+\sqcup S^0\sqcup S^-$ by the sign of $\langle\alpha,\rho^\vee\rangle$. Let $V^{\rho^\vee}$ be the sum of the
weight spaces in $S^0$, and let $V^{<0}$ be the sum of those in $S^-$. Let $N_V$ be the nilpotent cone. We put
\[
  \Phi=\ch_\q\C[V]=\prod_{\alpha\in S}\frac1{1-q_\alpha t^{-\alpha}},\qquad
  A(f)=\sum_{w\in W}(-1)^{\ell(w)}t^{w\rho}w(f),\qquad\Ind(f)=\frac{A(f)}{A(1)}.
\]
Formula (1) of \cite{KW} reads
\begin{equation}\tag{KW}\label{eq:KW}
  \ch_\q\C[N_V]=\sum_{\lambda\in\Lambda^+}M_\q(\lambda)\chi_\lambda,\qquad
  M_\q(\lambda)=\sum_{w\in W}(-1)^{\ell(w)}P_\q\bigl(w(\lambda+\rho)-\rho\bigr).
\end{equation}
Here $P_\q$ counts the functions on $S$ that vanish on $S^+$ and are weakly negative on $S^0$. The representation
is called Hesselink-type if $X_V:=\Ind\bigl(\Sp\bigr)$ lies in $\Z[\q]$. Krylov and Wang prove \eqref{eq:KW} when $V$
is Hesselink-type, $V$ is cofree, and $\C[V^{\rho^\vee}]$ is free over $\C[V^{\rho^\vee}]^T$ \cite[Prop.~1.3]{KW}. They
ask what decides the formula in general \cite[\S1.1]{KW}.

Let $I\subseteq\C[V^{\rho^\vee}]$ be the ideal generated by the $T$-invariant monomials of positive degree. The weakly
negative functions are exactly the monomials outside $I$. So $\sum_\lambda P_\q(\lambda)t^\lambda=\ch_\q\C[Z]$, where
$Z=V^{<0}\times\operatorname{Spec}\C[V^{\rho^\vee}]/I$. For a graded ring $R$ and a graded $R$-module $M$, we put
$\mathcal E(M/R)=\sum_{i\ge1}(-1)^{i-1}\ch_\q\Tor_i^R(M,\C)$. We also put
\[
  E_G=\Phi^{-1}\mathcal E\bigl(\C[V]/\C[V]^G\bigr),\qquad
  E_T=\prod_{\alpha\in S^0}(1-q_\alpha t^{-\alpha})\,\mathcal E\bigl(\C[V^{\rho^\vee}]/\C[V^{\rho^\vee}]^T\bigr).
\]
Finally, let $K_{N_V}=\Phi^{-1}\ch_\q\C[N_V]$ and $N_I=\prod_{S^0}(1-q_\alpha t^{-\alpha})\ch_\q(\C[V^{\rho^\vee}]/I)$. These
are the multigraded $K$-polynomials of $N_V$ and of $\operatorname{Spec}\C[V^{\rho^\vee}]/I$.

\begin{theorem}\label{thm:A}
For every $V$, formula \eqref{eq:KW} holds if and only if $K_{N_V}=\Ind\bigl(\Sp\cdot N_I\bigr)$. Both sides of this
identity are finite $\Z[\q]$-combinations of characters of $G$.
\end{theorem}

\begin{theorem}\label{thm:B}
Let $V$ be Hesselink-type. Then \eqref{eq:KW} holds if and only if $E_G=\Ind\bigl(\Sp\cdot E_T\bigr)$. Moreover,
$E_G=0$ if and only if $V$ is cofree, and $E_T=0$ if and only if $\C[V^{\rho^\vee}]$ is free over its $T$-invariants.
\end{theorem}

So the two hypotheses of \cite[Prop.~1.3]{KW} are the two sides of a single identity. If $\C[V^{\rho^\vee}]$ is free over
its invariants, then \eqref{eq:KW} holds if and only if $V$ is cofree. If \eqref{eq:KW} holds and $V$ is not cofree,
then $\C[V^{\rho^\vee}]$ is not free over its invariants. In the counterexample of \cite[\S5.3.1]{KW}, $E_G=0$, but the
right side is a nonzero character, located in degree $(4,1)$ (Example~\ref{ex:counter531}).

For cyclic quivers we decide the formula completely. For a forward path $a\to\dots\to b$, let $c(a,b)$ be the number
of odd steps $d_k-d_{k+1}$ along the path.

\begin{theorem}\label{thm:D}
Consider a cyclic quiver with dimension vector $(d_1,\dots,d_l)$. Formula \eqref{eq:KW} holds if and only if $V$ is
Hesselink-type. This happens if and only if two conditions hold. The first is that
\begin{equation}\label{eq:drop}
  c(a,b)\le d_a+d_b-2\min(d_a,\dots,d_b)
\end{equation}
on every forward path $a\to\dots\to b$ with at most $l-1$ arrows. The second is that either $\min_kd_k=1$, or at most
two of the steps $d_k-d_{k+1}$ around the cycle are odd.
\end{theorem}

Krylov and Wang proved \eqref{eq:KW} for cyclic quivers with equal dimensions and for $l=2$ \cite[Thm.~1.4]{KW}. For a
linear quiver we show that $X_V=1$ if and only if \eqref{eq:drop} holds on every interval (Theorem~\ref{thm:linear}).

\section{The criterion}

Let $R$ be graded by $\Z_{\ge0}^l$ with $R_0=\C$, and let $M$ be a graded $R$-module whose graded pieces are
finite-dimensional. Taking characters in the minimal graded free resolution \cite[\S1.5]{BH} gives
\begin{equation}\label{eq:euler}
  \sum_{i\ge0}(-1)^i\ch_\q\Tor_i^R(M,\C)=\ch_\q M/\dim_\q R.
\end{equation}
Suppose $M$ is not free, so that $\Tor_1\ne0$. By minimality, each $\Tor_{i+1}$ starts in a higher total degree than
$\Tor_i$. So the lowest part of $\Tor_1$ is not cancelled by any other term, and $\mathcal E(M/R)\ne0$. Hence
$\mathcal E(M/R)=0$ if and only if $M$ is free. This is the last part of Theorem~\ref{thm:B}.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
If $\mu+\rho$ is singular, then $A(t^\mu)=0$. Otherwise there is a $y\in W$ with $y\cdot\mu$ dominant, and then
$A(t^\mu)=(-1)^{\ell(y)}A(t^{y\cdot\mu})$ \cite[\S5.1]{KW}. Grouping terms in this way gives
$A\bigl(\sum_\mu P_\q(\mu)t^\mu\bigr)=A(1)\sum_\lambda M_\q(\lambda)\chi_\lambda$. So \eqref{eq:KW} says that
$A(1)\ch_\q\C[N_V]=A(\ch_\q\C[Z])$. Now $\ch_\q\C[Z]=\Phi\cdot\Sp\cdot N_I$, and $\Phi$ is $W$-invariant, so we may divide
by it. Both $K$-polynomials are polynomials by the syzygy theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Put $H_G=\dim_\q\C[V]^G$ and $H_T=\dim_\q\C[V^{\rho^\vee}]^T$. By \eqref{eq:euler}, $K_{N_V}=H_G^{-1}+E_G$ and
$N_I=H_T^{-1}+E_T$. Since $H_T$ has trivial weight, $\Ind\bigl(\Sp\cdot H_T^{-1}\bigr)=X_V/H_T$. This equals $H_G^{-1}$
by \cite[Lemma~2.3]{KW}, which does not use cofreeness. Now substitute these into Theorem~\ref{thm:A}.
\end{proof}

Suppose $V$ is cofree, with basic invariants of degrees $\q^{d_1},\dots,\q^{d_r}$. Then the Koszul complex gives
$K_{N_V}=\prod_j(1-\q^{d_j})$. So by Theorem~\ref{thm:A}, formula \eqref{eq:KW} becomes the polynomial identity
$\Ind\bigl(\Sp\cdot N_I\bigr)=\prod_j(1-\q^{d_j})$. This identity only involves $S^+$, the torus action on $V^{\rho^\vee}$
and the numbers $d_j$.

\begin{corollary}\label{cor:freefree}
Let $V$ be cofree, and suppose that $\C[V^{\rho^\vee}]$ is free over $\C[V^{\rho^\vee}]^T$. Then \eqref{eq:KW} holds if and
only if $V$ is Hesselink-type.
\end{corollary}

\begin{proof}
Since $V$ is cofree, $E_G=0$, so $K_{N_V}=H_G^{-1}$. Since $\C[V^{\rho^\vee}]$ is free, $E_T=0$, so $N_I=H_T^{-1}$. By
Theorem~\ref{thm:A}, formula \eqref{eq:KW} then says $H_G^{-1}=\Ind(\Sp)/H_T=X_V/H_T$, that is, $X_V=H_T/H_G$. If this
holds, then $X_V$ has trivial weight, so $V$ is Hesselink-type. The converse is \cite[Prop.~1.3]{KW}.
\end{proof}

So an example of \eqref{eq:KW} outside the Hesselink-type class must fail one of the two freeness conditions. The
formulas that Krylov and Wang find outside this class \cite[\S5.2]{KW} change the sets $S^+$, $S^0$ and $S^-$, so they
are variants of \eqref{eq:KW} rather than instances of it.

\begin{proposition}\label{prop:toric}
Let $p_1,\dots,p_s$ be the Hilbert basis of the $T$-invariant monomials in $\C[V^{\rho^\vee}]$. Write $[m]$ for the
character of a monomial $m$. Then $N_I=\sum_J(-1)^{|J|}[\operatorname{lcm}p_J]$. Suppose moreover that
$\C[V^{\rho^\vee}]^T=\C[p_1,\dots,p_s]$ is a polynomial ring. Then
$E_T=\sum_J(-1)^{|J|}\bigl([\operatorname{lcm}p_J]-[\textstyle\prod_Jp_j]\bigr)$, and $E_T=0$ if and only if the $p_j$ have
pairwise disjoint supports.
\end{proposition}

\begin{proof}
The first formula is the Euler characteristic of the Taylor resolution of $\C[V^{\rho^\vee}]/I$ \cite{Ta}. The second
follows from $H_T^{-1}=\prod_j(1-[p_j])$. Now suppose $p_1=ga$ and $p_2=gb$ with $g\ne1$. Then $p_2a\in(p_1)$ but
$a\notin(p_1)$. So $p_1,\dots,p_s$ is not a regular sequence, and therefore the Koszul homology $H_1=\Tor_1$ is
nonzero \cite[Cor.~1.6.19]{BH}.
\end{proof}

\section{The examples of Krylov and Wang}

\begin{example}[{\cite[\S5.3.1]{KW}}]\label{ex:counter531}
Let $G=SL_2\times SL_3$ and $V=(L_2\oplus\C)\boxtimes U^*$. We grade $L_2\boxtimes U^*$ by $q_1$ and $\C\boxtimes U^*$
by $q_2$. Then $V$ is cofree, so $E_G=0$. Use the coordinates $x_1,\dots,x_4$ of $V^{\rho^\vee}$ from \cite{KW}. The
invariant ring is $\C[x_1x_2x_3,x_1x_2x_4]$. Its Koszul complex has
$\Tor_1=\bigl(\C[V^{\rho^\vee}]/(x_1x_2)\bigr)(x_4,-x_3)$, and no higher terms. So
\[
  E_T=[x_1x_2x_3x_4]\bigl(1-[x_1x_2]\bigr)=q_1^3q_2t^{\varepsilon_2}-q_1^5q_2,\qquad
  \Ind\bigl(\Sp\cdot E_T\bigr)=-q_1^4q_2\chi_{0\boxtimes U^*}+q_1^4q_2^2+q_1^5q_2\chi_{L_2\boxtimes\C}-q_1^7q_2^2.
\]
This is nonzero, so \eqref{eq:KW} fails. The right side of \eqref{eq:KW} minus $\ch_\q\C[N_V]$ is $\Phi$ times this
character. So the first difference is in degree $(4,1)$, where one copy of $\C\boxtimes U^*$ is missing. This matches
the direct computation in \cite{KW}.
\end{example}

\begin{example}[{\cite[Prop.~4.8]{KW}}]
Let $G=SL_2^l$ and $V=\bigoplus_k(L_1)_k\boxtimes(L_1)_{k+1}$. Then $V$ is cofree. The ring $\C[V^{\rho^\vee}]^T$ is
generated by $p_1,\dots,p_l,p_+,p_-$ with the relation $p_+p_-=\prod p_k$, so $E_T\ne0$. Here both sides of
Theorem~\ref{thm:B} are zero. The computation in \cite{KW} is the proof that the right side vanishes.
\end{example}

\begin{example}[{\cite[Ex.~5.2]{KW}}]
Let $G=SL_3$ and $V=U^{\oplus3}\oplus U^*$. Then $V$ is coregular but not cofree \cite[Thm.~2.8]{SW}. Also
$\C[V^{\rho^\vee}]^T=\C[x_1y,x_2y,x_3y]$, so both $E_G$ and $E_T$ are nonzero. The formula holds \cite{KW}, so the two
sides of Theorem~\ref{thm:B} are equal and nonzero.
\end{example}

The proof of Theorem~\ref{thm:A} works without change for the variants in \cite[\S5.2]{KW}. A variant holds if and
only if $K_{N_V}=\Ind(K_{Z'})$ for the corresponding scheme $Z'$. If we keep all the $\Tor$ terms, the obstruction
goes away.

\begin{theorem}\label{thm:C}
Define $P^\natural_\q$ by $\sum_\lambda P^\natural_\q(\lambda)t^\lambda=\ch_\q\C[V^{<0}\oplus V^{\rho^\vee}]/H_T$, and let
$M^\natural_\q$ be its alternating sum as in \eqref{eq:KW}. Then
$\sum_i(-1)^i\ch_\q\Tor_i^{\C[V]^G}(\C[V],\C)=\sum_\lambda M^\natural_\q(\lambda)\chi_\lambda$ if and only if $V$ is
Hesselink-type.
\end{theorem}

\begin{proof}
As in the proof of Theorem~\ref{thm:A}, the identity says $\Phi/H_G=\Phi X_V/H_T$, that is, $X_V=H_T/H_G$. This holds
for Hesselink-type $V$ by \cite[Lemma~2.3]{KW}. Conversely, it forces $X_V$ to have trivial weight.
\end{proof}

For the adjoint representation, $P^\natural_q$ is Lusztig's $q$-analogue, and Theorem~\ref{thm:C} is Hesselink's
formula \cite{He}. In general $P^\natural_\q=P_\q$ exactly when $E_T=0$.

\section{Cyclic quivers}\label{sec:cyclic}

Let $G=\prod_kGL(K_k)$ with $\dim K_k=d_k$, and let $V=\bigoplus_k\operatorname{Hom}(K_k,K_{k+1})$, with indices taken
modulo $l$. Put $Q=q_1\cdots q_l$. We give the basis vector $(k,i)$ of $K_k$ the value $(d_k+1-2i)/2$. So the values on
$K_k$ form the centered set $C_{d_k}$.

\begin{lemma}\label{lem:cycfree}
The ring $\C[V^{\rho^\vee}]$ is free over $\C[V^{\rho^\vee}]^T$.
\end{lemma}

\begin{proof}
The weights in $S^0$ are the edges $(k,j)\to(k+1,i)$ between equal values. Each vertex has at most one incoming edge
and at most one outgoing edge. A monomial is $T$-invariant exactly when its exponents form a circulation. So the
invariant monomials are generated by the cycles of this graph, and these cycles are disjoint. Now apply
Proposition~\ref{prop:toric}.
\end{proof}

\begin{proof}[Proof of the first equivalence in Theorem~\ref{thm:D}]
The representation $V$ is cofree, because it is the degree-one part of a $\Z/l$-graded Lie algebra \cite{KW}. By
Lemma~\ref{lem:cycfree}, $\C[V^{\rho^\vee}]$ is free over its $T$-invariants. Now apply Corollary~\ref{cor:freefree}.
\end{proof}

\subsection{Necessity of the inequality}
Let $V^{\le0}=V^{<0}\oplus V^{\rho^\vee}$. It is stable under the Borel subgroup $B$ whose roots are negative on
$\rho^\vee$. Let $\pi\colon Y=G\times_BV^{\le0}\to V$. Since $\Sp\cdot\Phi=\ch\C[V^{\le0}]$, the theorem of
Borel--Weil--Bott in the form \cite[II.5]{Ja} gives
\begin{equation}\label{eq:collapse}
  X_V\Phi=\sum_i(-1)^i\ch H^i(Y,\mathcal O_Y).
\end{equation}
Each $H^i(Y,\mathcal O_Y)$ is a finitely generated $\C[V]$-module supported on $G\cdot V^{\le0}$. So its Hilbert series
has a pole of order at most $\dim G\cdot V^{\le0}$ at $q=1$. If $X_V=1$, the left side has a pole of order $\dim V$.
Hence $X_V=1$ forces $G\cdot V^{\le0}=V$.

\begin{lemma}\label{lem:rank}
For a linear quiver $K_1\to\dots\to K_n$, we have $G\cdot V^{\le0}=V$ if and only if \eqref{eq:drop} holds on every
interval.
\end{lemma}

\begin{proof}
By Gabriel's theorem \cite{Ga}, the open orbit consists of the representations in which every composite $K_a\to K_b$
has rank $m=\min(d_a,\dots,d_b)$. So we need a generic element of $V^{\le0}$ to have these ranks. The maps in
$V^{\le0}$ only have entries from a value to a value that is not larger. By the Lindstr\"om--Gessel--Viennot lemma
\cite{GV}, the generic rank of $K_a\to K_b$ is the largest number of vertex-disjoint paths from layer $a$ to layer $b$
along which the value never increases.

At an odd step a path goes between integers and half-integers, so it loses at least $\frac12$. Take $m$ such
disjoint paths. Their starting values add up to at most $m(d_a-m)/2$, and their end values add up to at least
$-m(d_b-m)/2$. Comparing gives \eqref{eq:drop}. Conversely, suppose \eqref{eq:drop} holds. We look for $m$ paths that
move as a block of consecutive values. The offset of the block must be a nonincreasing sequence with
$s_j\in C_{d_j-m+1}$. The greedy choice works exactly when $c(i,j)\le d_i+d_j-2m$ for $a\le i<j\le b$, and this
follows from \eqref{eq:drop} on $[i,j]$.
\end{proof}

Now take a cyclic quiver. Setting $q_k=0$ deletes the arrow $k$, so $X_V|_{q_k=0}=X_{W_k}$ for the linear quiver $W_k$.
If $V$ is Hesselink-type, then $X_V=H_T/H_G$ is a series in $Q$, so $X_{W_k}=1$. Every path with at most $l-1$ arrows
lies in some $W_k$. So \eqref{eq:drop} is necessary. For example, the $5$-cycle $(1,3,4,5,6)$ is not Hesselink-type,
because the path from $3$ around to $1$ has $c=4>3+1-2$.

\subsection{The linear case}

\begin{lemma}\label{lem:E}
Let $y_1,\dots,y_p$ be the torus variables of $GL_p$, in order of decreasing value. Let
$\mathcal T\subseteq\{1,\dots,p-1\}$, let $w_t$ be further variables, and let $a\in\Z_{\ge0}^p$ with $a_j\le p-j$. Then
$\Ind_{GL_p}\bigl(y^{-a}\prod_{t<j,\,t\in\mathcal T}(1-qy_j/w_t)\bigr)$ equals $q^{|a|}\prod_jw_j^{-a_j}$ if $a_j=0$ for every
$j\notin\mathcal T$, and $0$ otherwise.
\end{lemma}

\begin{proof}
We induct on $p$, using the Levi subgroup $GL_1\times GL_{p-1}$. The factors with $t\ge2$ give the case $p-1$. The
factors with $t=1$ give $\sum_k(-q/w_1)^ke_k(y_2,\dots,y_p)$. In a monomial $y_1^{-a_1}y_S$, the shifted exponents are
distinct only if $S=\{2,\dots,k+1\}$ with $k=a_1$. This case contributes a cycle of length $a_1+1$ and the term
$q^{a_1}w_1^{-a_1}$. If $1\notin\mathcal T$, only $k=0$ is available.
\end{proof}

\begin{lemma}\label{lem:trans}
Let $K\to K'$ be an arrow with $\dim K=p$ and $\dim K'=s$, and let $y$ and $z$ be their torus variables. Let
$F=\prod_{S^+_{K\to K'}}(1-qt^{-\alpha})$ be the product for this arrow, and put $\sigma=\lfloor(s-p+1)/2\rfloor$. Suppose
$a_j\le p-j$ for all $j$.
\begin{enumerate}[label=(\alph*)]
\item If $\sigma\ge0$, then $\Ind_{GL(K)}(y^{-a}F)=q^{|a|}\prod_jz_{j+\sigma}^{-a_j}
\sum_{\lambda\subseteq(\sigma^p)}(-q)^{|\lambda|}\chi_\lambda(K)s_{\lambda'}(z_1^{-1},\dots,z_\sigma^{-1})$.
\item If $\sigma<0$, then $\Ind_{GL(K)}(y^{-a}F)=q^{|a|}\prod_jz_{j+\sigma}^{-a_j}$ when $1\le j+\sigma\le s$ for every $j$ with
$a_j>0$, and $\Ind_{GL(K)}(y^{-a}F)=0$ otherwise.
\end{enumerate}
\end{lemma}

\begin{proof}
The weight $z_i/y_j$ lies in $S^+$ exactly when $i\le\min(s,j-1+\sigma)$. If $\sigma\ge0$, the pairs with $i\le\sigma$
form a factor that is symmetric in $y$. We expand it by the dual Cauchy identity \cite[(I.4.3$'$)]{Mac2}, and the
rest is Lemma~\ref{lem:E} with $w_t=z_{t+\sigma}$. If $\sigma<0$, we use Lemma~\ref{lem:E} with
$\mathcal T=\{t:1\le t+\sigma\le s\}$.
\end{proof}

\begin{theorem}\label{thm:linear}
A linear quiver has $X_V=1$ if and only if \eqref{eq:drop} holds on every interval.
\end{theorem}

\begin{proof}
We showed above that the condition is necessary. For the converse, apply $\Ind_{GL(K_1)},\dots,\Ind_{GL(K_n)}$ in
turn, using Lemma~\ref{lem:trans}. Put $\sigma_k=\lfloor(d_{k+1}-d_k+1)/2\rfloor$. A variable that gets a nonzero
exponent at step $k$ sits at a position $i\le\sigma_k$ from the top, and its exponent is at most $d_k$. After that it
moves by $\sigma_\ell$ at each step $\ell$, and the term dies if the variable leaves $[1,d_{\ell+1}]$. We have
$\sigma_\ell=(d_{\ell+1}-d_\ell+\varepsilon_\ell)/2$, where $\varepsilon_\ell$ is the parity of the step. So the position of
the variable at $K_u$ is at most $\frac12(d_u-d_k+c(k,u))$.

Suppose $\min(d_k,\dots,d_u)<d_k$, and let $u^*$ be the first index where the minimum is reached. Then \eqref{eq:drop}
on $[k,u^*]$ makes the position at most $0$, so the term has died. Otherwise \eqref{eq:drop} shows that position plus
exponent is at most $d_u$. This is the hypothesis of Lemma~\ref{lem:trans} at the next step. At $K_n$, all shifted
exponents lie in $\{0,\dots,d_n-1\}$, so only $a=0$ gives a nonzero term. Hence only the term with all $\lambda_k=0$
survives, and $X_V=1$.
\end{proof}

\subsection{Sufficiency for cycles}
In the computations below, the variables of $GL_p$ are ordered by decreasing value. A monomial $u^\beta$ moves the
entry at position $j$ to position $j-\beta_j$. The induction $\Ind_{GL_p}(u^\beta)$ is nonzero only when the numbers
$\beta_j+p-j$ are distinct. We use the following count many times.

\begin{lemma}\label{lem:freeze}
Suppose that $1\le j-\beta_j\le p$ for every $j$. Suppose also that, for some $S$, we have $\beta_j\le0$ for $j\le S$
and $j-\beta_j>S$ for $j>S$. Then $\Ind_{GL_p}(u^\beta)$ is $0$ or $\pm1$, and it is $0$ unless $\beta_j=0$ for all
$j\le S$.
\end{lemma}

\begin{proof}
If the numbers are distinct, then $j\mapsto j-\beta_j$ is a permutation $\pi$ of $[1,p]$. So $\beta+\rho$ is a
permutation of $\rho$, and $\Ind_{GL_p}(u^\beta)=\operatorname{sgn}\pi$. The permutation $\pi$ maps $[S+1,p]$ into itself.
So it maps $[1,S]$ onto itself, with $\pi(j)\ge j$ for every $j\le S$. Hence $\pi$ is the identity on $[1,S]$.
\end{proof}

The end of the proof of Theorem~\ref{thm:linear} is the case $S=p$ of this lemma. Now let $V$ be a cyclic quiver.
Rotate it so that $s=d_1=\min_kd_k$, and put $p=d_l$, $\delta=p-s$, $h=\lfloor\delta/2\rfloor$ and
$\tilde r=\lceil\delta/2\rceil$. Let $x$ and $y$ be the variables of $K_1$ and $K_l$. The weight $x_i/y_j$ of the closing
arrow lies in $S^+$ exactly when $j>i+\delta/2$. So the product for this arrow is
\begin{equation}\label{eq:closing}
  \Bigl[\sum_{\mu\subseteq(\tilde r^s)}(-q_l)^{|\mu|}\chi_\mu(K_1)^*s_{\mu'}(y_{p-\tilde r+1},\dots,y_p)\Bigr]
  \prod_{1\le i<k\le s}\Bigl(1-q_l\frac{y_{k+h}}{x_i}\Bigr).
\end{equation}
The first factor collects the pairs with $j>s+\delta/2$. In the second factor, $x_i$ has exponent at most $s-i$. This is
the hypothesis of Lemma~\ref{lem:trans} at $K_1$. Also, $\chi_\mu(K_1)^*$ commutes with $\Ind_{GL(K_1)}$.

We apply $\Ind_{GL(K_1)},\dots,\Ind_{GL(K_{l-1})}$ as in Theorem~\ref{thm:linear}, and finish with $\Ind_{GL(K_l)}$. Let
$C=2c$ be the number of odd steps around the cycle. We assume \eqref{eq:drop} on every forward path with at most
$l-1$ arrows. Every path used in the computation has at most $l-1$ arrows, and none goes below $s$. So the bounds of
Theorem~\ref{thm:linear} hold throughout. In particular, every negative exponent ends at a position at most $p$.

The negative exponents created at the arrows $k\ge2$ arrive at $K_l$ within the top
$S=\frac12(d_l-d_2+c(2,l))$ positions. By \eqref{eq:drop} on the path $K_2\to\dots\to K_l\to K_1$, we have $S\le h$. The
positive exponents are those of the $y_{k+h}$ and those of the block of $\mu$, which starts at position $s+h+1$. They
move up by at most $k-1$ and by at most $s$, so they end below position $h$. By Lemma~\ref{lem:freeze}, every term with
some $\lambda_k\ne0$, $k\ge2$, is zero.

\begin{proposition}\label{prop:cycclass}
Under these assumptions, $V$ is Hesselink-type if $s=1$ or $C\le2$. Moreover $X_V=\prod_{j\le s}(1-Q^j)/(1-Q)$ when
$C=0$, and $X_V=\prod_{j\le s}(1-Q^j)$ when $C=2$.
\end{proposition}

\begin{proof}
Suppose first that $s=1$. By Lemma~\ref{lem:freeze}, a nonzero term permutes the positions of $K_l$. So
$|\lambda_1|=|\mu|$, and the $GL_1$-label $x^{|\lambda_1|-|\mu|}$ of $K_1$ is trivial.

Next suppose $C=0$. Then the $x_i^{-1}$ arrive at the positions $h+i$. These form the window $R=[h+1,h+s]$, which is
also where the $y_{k+h}$ sit. Every exponent of \eqref{eq:closing} keeps its entry inside $R$, because $a_i\le s-i$
and $b_k\le k-1$. The block of $\lambda_1$ arrives in $[S+1,h]$ and moves down by at most $s$, so it does not pass $R$.
The block of $\mu$ lies below $R$ and ends at positions at least $h+1$. We apply Lemma~\ref{lem:freeze} to $[1,h]$, and
its mirror image to $[h+s+1,p]$. This gives $\lambda_1=\mu=0$. What remains is the product
$\prod_{i<k}(1-Qy_{k+h}/y_{i+h})$ on $R$. By Macdonald's identity \cite{Mac},
$\Ind_{GL_s}\prod_{\alpha>0}(1-Qt^{-\alpha})=\sum_{w\in S_s}Q^{\ell(w)}=\prod_{j\le s}(1-Q^j)/(1-Q)$.

Finally suppose $C=2$. Put $\sigma_1=\lfloor(d_2-s+1)/2\rfloor$. By \eqref{eq:drop}, $1\le\min(\sigma_1,\tilde r)$. Count
positions of $K_l$ starting from $S+1$. The block of $\lambda_1$ occupies $[1,\sigma_1]$ and $x_i^{-1}$ sits at
$\sigma_1+i$, and these exponents are negative. The variable $y_{k+h}$ sits at $\sigma_1-1+k$ and the block of $\mu$
occupies $[\sigma_1+s,\sigma_1+s-1+\tilde r]$, and these exponents are positive. Every positive exponent ends at a
position at least $\sigma_1$, and every negative one at a position at most $\sigma_1+s$. So Lemma~\ref{lem:freeze} and
its mirror image freeze everything outside the window $[\sigma_1,\sigma_1+s]$. Call the variables of the window
$u_0,\dots,u_s$. Position $0$ carries the bottom variable of the $\lambda_1$ block, position $s$ carries the top
variable of the $\mu$ block, and the positions $1,\dots,s-1$ carry the $x_i^{-1}$ and the $y_{k+h}$.

We now sum the dual Cauchy expansions back up, after rescaling $x$ by $q_l$. Position $0$ carries
$\prod_a(1-Qx_a/u_0)$, and position $s$ carries $\prod_a(1-u_s/x_a)$. The pairs give
$(1-Q)^{s-1}\prod_{1\le i<j<s}(1-Qu_j/u_i)$. We first induce over $GL_1\times GL_{s-1}\times GL_1$ and use Macdonald's
identity. This leaves $\prod_{j<s}(1-Q^j)$ times $\Ind_{GL_{s+1}}(u_0^{-k}u_s^{k'})$ with $0\le k,k'\le s$. This is
nonzero only for $k=k'=0$, which gives $1$, and for $k=k'=s$. The second case is the transposition of the two ends,
and its coefficient is $-(-Q)^se_s(x)(-1)^se_s(x^{-1})=-Q^s$. So $X_V=\prod_{j<s}(1-Q^j)\cdot(1-Q^s)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
It remains to show that $V$ is not Hesselink-type when $s\ge2$ and $C\ge4$. Along any path in $V^{\le0}$, the values
never increase, and they drop by at least $\frac12$ at each odd step. So the loop $\phi$ at $K_1$ lowers values by at
least $c$. This shows that $G\cdot V^{\le0}\subseteq N_V$, and that $\rk\phi\le\max(0,s-c)$ on $G\cdot V^{\le0}$.
Since $C>0$, the graph of Lemma~\ref{lem:cycfree} has no cycle, so $H_T=1$. Suppose $V$ were Hesselink-type. Then
$X_V=1/H_G$, and \eqref{eq:collapse} reads $\sum_i(-1)^i\ch H^i(Y,\mathcal O_Y)=\ch\C[N_V]$. Comparing poles gives
$\dim G\cdot V^{\le0}\ge\dim N_V=\dim V-s$.

On the other hand, consider the nilpotent $s\times s$ matrices of rank at most $\max(0,s-c)$. They form a set
$\mathcal S$ of codimension $s^2$ if $c\ge s$, and of codimension $c^2+s-c$ otherwise. In both cases the codimension is
more than $s$. Write $\phi=A_l\psi$, where $\psi\colon K_1\to K_l$ is the composite of the other arrows. On the open set
where $\psi$ is injective, the map $A_l\mapsto A_l\psi$ is a linear surjection onto $\mathfrak{gl}_s$. So the condition
$\phi\in\mathcal S$ has codimension $\operatorname{codim}\mathcal S$ there. By Lemma~\ref{lem:rank}, a generic point of
$V^{\le0}$ has $\psi$ injective. Hence $\dim G\cdot V^{\le0}\le\dim V-\operatorname{codim}\mathcal S<\dim V-s$. This is a
contradiction.
\end{proof}

\begin{example}\label{ex:counter2}
The cycle $(2,5,4,5)$ satisfies \eqref{eq:drop} on every path with at most $l-1$ arrows. So every cut has $X=1$, by
Theorem~\ref{thm:linear}. But here $s=c=2$, so it is not Hesselink-type. This shows that $X_{W_k}=1$ for all $k$ is
not enough.
\end{example}

For a Hesselink-type cycle, $X_V=H_T/H_G=\prod_{j\le s}(1-Q^j)/\prod_\Gamma(1-Q^{s_\Gamma})$. The product runs over the
cycles $\Gamma$ of the graph of Lemma~\ref{lem:cycfree}, and $s_\Gamma$ is the number of times $\Gamma$ winds around the
quiver.

\section*{Acknowledgments}
I thank Vasily Krylov for posing this question and for discussing the details with me. The question comes from his
paper with Feng Wang \cite[\S1.1]{KW}.

\section*{Statement on the use of AI}
The proofs in this paper were developed with Claude (Anthropic), a large language model; the key ideas came
mainly from the model. The text was drafted by the model and then revised by the author.

\end{document}